\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[left=32mm,right=32mm,top=29mm,bottom=29mm,headheight=24pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{fancyhdr,tikz,caption}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{titlesec}
\usepackage{enumitem}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{162F45}
\definecolor{sea}{HTML}{006C68}
\definecolor{rust}{HTML}{A43F19}
\definecolor{soft}{HTML}{D8ECEA}
\definecolor{faint}{HTML}{DFE6EC}
\definecolor{muted}{HTML}{526573}
\hypersetup{pdftitle={Moving Observers in Finite Logic},pdfauthor={Mingli Yuan},
  pdfsubject={Worlds, routes and the cost of a joint answer},
  pdfkeywords={arXiv math.CO, math.LO, MSC2020 05C05, 03B05, 51M10, 68Q25, finite logic, joint observation, tree search, rainbow matching, hyperbolic geometry, decision trees},
  colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea}
\renewcommand{\headrule}{\hbox to\headwidth{\color{faint}\leaders\hrule height .55pt\hfill}}
\fancypagestyle{first}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{2ex plus .4ex minus .2ex}{1.15ex}
\titlespacing*{\subsection}{0pt}{1.45ex plus .3ex minus .2ex}{.65ex}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathcal T}
\newcommand{\A}{\mathcal A}
\newcommand{\Path}{\mathcal P}
\newcommand{\bits}[1]{\texttt{#1}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\lgc}[1]{\lceil\log_2 #1\rceil}
\newcommand{\edit}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\selectfont
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\title{Moving Observers in Finite Logic}
\author{Mingli Yuan}
\date{19 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
\thispagestyle{first}
\begin{center}
{\fontsize{23}{27}\selectfont\bfseries\color{ink}\@title\par}
\vspace{4pt}
{\large\itshape Worlds, routes and the cost of a joint answer\par}
\vspace{9pt}
{\large\href{https://orcid.org/0000-0002-6202-5671}{\@author}\par}
\end{center}}
\makeatother
\renewenvironment{abstract}
  {\begin{quotation}\small\noindent\textbf{Abstract.}\space\ignorespaces}
  {\end{quotation}}
\begin{document}
\maketitle
\begin{abstract}
A world is a fixed vertex of a tree. A visit to a vertex reveals whether the world is there and, if it is elsewhere, which edge leads to it. We ask how far the observer must walk to learn several Boolean answers together. For each placement of finitely many worlds, a rooted subtree determines both optimal costs. An observer who can turn in response to a reading pays its height. A route chosen in advance costs twice its number of edges less its height. We characterize the tables admitting a placement and a fixed travel budget that suffice for every proper sublist of the answers but fail for the full list. This happens exactly when we can choose disjoint pairs of worlds, one pair per answer, differing only in that answer. For the five truth patterns of an earlier example the minimum is seven worlds. On the integral Cayley tree, a scan along the Pell axis finds exactly one disagreement between two columns whenever the two centers of a hyperbolic wall differ.
\end{abstract}
{\small\noindent\textbf{arXiv subjects.} Primary math.CO (Combinatorics). Secondary math.LO (Logic).\par
\par}

\section{Keep the world still}\label{intro}
The five rows of \cite{logic} are \(a=\bits{000}\), \(b=\bits{010}\), \(c=\bits{100}\),
\(d=\bits{001}\) and \(e=\bits{111}\), in column order \(P,Q,R\). At \(c\) the implication
\(P\to Q\) fails. What happens to that failure when the observer takes one step?

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\foreach \i/\pos/\cod/\bit in {0/-1/e/111,1/0/c/100,2/1/d/001}{
 \begin{scope}[xshift={\i*5cm}]
  \draw[muted,line width=.75pt] (-1.9,0)--(1.9,0) (0,-.6)--(0,.9);
  \foreach \q in {-1,1}{\draw[muted,line width=.5pt] (\q,.42)--(\q,-.42);}
  \foreach \q in {-1,0,1}{\fill[ink] (\q,0) circle (1.55pt);}
  \filldraw[draw=rust,fill=rust] (0,1.03)--(.13,.9)--(0,.77)--(-.13,.9)--cycle;
  \node[above right,rust,inner sep=1pt] at (.12,.88) {\(x\)};
  \ifnum\i=0 \draw[sea,->,line width=1.5pt] (-.88,0)--(-.12,0);\fi
  \ifnum\i=1 \draw[sea,->,line width=1.5pt] (0,.11)--(0,.7);\fi
  \ifnum\i=2 \draw[sea,->,line width=1.5pt] (.88,0)--(.12,0);\fi
  \draw[sea,line width=1.2pt,fill=white] (\pos,0) circle (3.25pt);
  \node[ink] at (0,-.91) {\(\cod\)\quad\texttt{\bit}};
 \end{scope}}
\end{tikzpicture}
\par\captionof{figure}{Three views of the same world \(x\) (diamond). The observer (ring) moves along the horizontal path. The arrow gives the first step towards \(x\). Only the middle observation refutes \(P\to Q\).}\label{fig:first}\par\endgroup\medskip

Give the four directions left, up, right and down the codes \(d,c,e,b\), respectively, and use \(a\) when the observer is at the world. Read Figure~\ref{fig:first} from left to right. The row changes twice, although the world never moves. If the world were instead at the middle station, the readings would be \(e,a,d\). The outer observations agree in both experiments.

A question in \cite[\S10]{logic} concerned answers that can be obtained in pairs but cannot all be obtained together. For a moving observer, a similar obstruction depends on whether the route is fixed in advance. Sections~\ref{motion}--\ref{seven} give a criterion for a list of answers to fail collectively while every shorter list succeeds.

In Sections~\ref{caysec}--\ref{pop} we realize the four directions by signed wall readings in the Cayley model \cite{cayley}. On the Pell axis the exceptional reading detects the sign of the displacement in \cite{centers}.

\clearpage
\section{What a station can distinguish}\label{stations}
Let \(\T\) be a tree, possibly infinite. A finite nonempty set \(\Omega\) of named worlds is placed injectively at vertices. We use the same letter for a world and its vertex. A \emph{station} is any vertex \(s\). Its reading \(D_s(x)\) is the symbol \emph{here} if \(s=x\), and otherwise the first edge of the unique path from \(s\) to \(x\). Incident edges have distinct names known to the observer. The observer knows the placement and the possible worlds. Only the choice of \(x\) is hidden.

The outputs to be learned are functions \(f_1,\ldots,f_m\colon\Omega\to\{0,1\}\). For a set \(I\) of indices write \(f_I=(f_i)_{i\in I}\). These outputs may differ from the bits used to encode a station reading. All strategies are deterministic and must be correct on every world. We allow free computation on the readings.

\subsection*{Paths as witnesses}
Write \([x,y]\) for the vertex set of a path, including its endpoints. For \(x\ne y\),
\begin{equation}\label{eq:sep}
 D_s(x)\ne D_s(y)\quad\Longleftrightarrow\quad s\in[x,y].
\end{equation}
At an interior vertex the directions are different. At an endpoint one answer is \emph{here}. From outside the path both routes start towards the same junction. Thus the stations in \(S\) distinguish exactly the pairs whose paths they meet. Equivalently, the indistinguishable classes are the observed vertices individually and the components of \(\T\setminus S\), restricted to \(\Omega\) and with empty classes removed.

\begin{proposition}[Stations chosen in advance]\label{prop:stations}
Let \(\Path_I=\{[x,y]: f_I(x)\ne f_I(y)\}\). The minimum number of stations whose full readings determine \(f_I\) is the maximum number of pairwise vertex-disjoint paths in \(\Path_I\).
\end{proposition}
\begin{proof}
By \eqref{eq:sep}, the answer vector is constant on every class exactly when \(S\) meets all these paths. The packing formula is the classical subtree transversal equality \cite[\S1]{alon}. Here is its short proof. Both values vanish for the empty family. Otherwise root the finite span of the paths. Select a path whose nearest vertex to the root is as deep as possible, record that vertex and delete every path containing it. Any path meeting the selected one contains the recorded vertex. Indeed, the two nearest vertices are ancestors of the meeting point and the recorded one is deeper or equal. The selected paths are therefore disjoint, and the recorded vertices meet the entire family.
\end{proof}

\edit{Relation to search}
The reading is the vertex query of tree search \cite{onak} and the noiseless tree case of graph search \cite{emam}. The distinction between remote queries and the distance walked also occurs in search with unreliable advice \cite{walk}. Here every direction is reliable. Two worlds may require the same output, so a successful observer can stop before reaching either of them.

\clearpage
\section{The distance an observer must walk}\label{motion}
Start at a fixed vertex \(o\), read there for free and pay one for each edge traversed. Every visit supplies the full reading. There is no return requirement. A \emph{fixed route} is a walk specified before seeing any readings. An \emph{adaptive walk} can choose the next edge or stop after each reading. We charge the worst case.

For a pair \(x,y\) let \(g(x,y)\) be the nearest vertex of \([x,y]\) to \(o\), the last shared vertex of the paths from \(o\) to \(x\) and \(y\). Define
\begin{equation}\label{eq:hull}
 H_I=\{o\}\cup\!\!\bigcup_{f_I(x)\ne f_I(y)}[o,g(x,y)],\qquad
 b_I=|E(H_I)|,\qquad h_I=\max_{v\in H_I}\dist(o,v).
\end{equation}
Any walk from \(o\) meeting \([x,y]\) must visit \(g(x,y)\). The subtree \(H_I\) therefore records precisely the part of the tree a fixed route must cover.

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\coordinate (o) at (0,0);
\coordinate (l) at (-1.45,.25);
\coordinate (r) at (1.45,.25);
\coordinate (s) at (2.9,.5);
\coordinate (u) at (-2.9,.5);
\coordinate (v) at (4.35,.75);
\draw[sea,line width=1.65pt] (u)--(l)--(o)--(r)--(s)--(v);
\foreach \p/\a in {u/-1,v/1}{
 \foreach \b/\out in {1/1,-1/0}{
  \draw[muted,thick] (\p)--++({\a*1.1},{\b*.66}) node[circle,fill=ink,inner sep=1.8pt]{} node[xshift={\a*.3cm}]{\(\out\)};
 }
 \draw[rust,fill=white,line width=1.25pt] (\p) circle (3pt);
 \node[above=3pt,rust] at (\p) {\(\p\)};
}
\foreach \p in {l,r,s}{\fill[sea] (\p) circle (2pt);}
\fill[ink] (o) circle (2.5pt) node[below=4pt]{\(o\)};
\draw[muted,->] (-.25,-.89) -- (-2.9,-.89) node[above,midway]{\scriptsize \(2\)};
\draw[muted,->] (-2.9,-1.10) -- (4.35,-1.10) node[above,pos=.73]{\scriptsize \(2+3\)};
\node[muted,anchor=east,font=\footnotesize] at (-3.13,-1) {fixed route};
\end{tikzpicture}
\par\captionof{figure}{The two pairs require visits to \(u\) and \(v\). Here \(H_I\) has five edges and height three. A fixed route can finish at \(v\) after seven moves. With feedback, three moves always suffice. The digits at the four leaves are output values.}\label{fig:routes}\par\endgroup\medskip

\begin{theorem}[Two travel costs]\label{thm:costs}
The optimal travel costs are
\[
  L_{\rm fixed}(I)=2b_I-h_I,\qquad L_{\rm adaptive}(I)=h_I.
\]
\end{theorem}
\begin{proof}
A fixed route works exactly when it covers \(H_I\), by \eqref{eq:sep}. Excursions outside it can be dropped. To end at \(v\in H_I\) one must cross every edge outside \([o,v]\) at least twice and every edge on it at least once. Visit the side branches on the way to a deepest \(v\), returning from each before continuing.

For an adaptive walk a differing pair with junction at depth \(h_I>0\) gives the lower bound. Its two transcripts agree until that depth at the earliest. For the upper bound follow the direction towards the world, stopping at \emph{here} or after \(h_I\) moves. If two worlds still had the same transcript and different outputs, their common route would have visited their junction, where the readings differ. This also deals with \(h_I=0\).
\end{proof}
\edit{Stopping without identifying the world}
For a concrete case, set both leaf values adjacent to \(v\) in Figure~\ref{fig:routes} to zero. The entire right branch drops out of \(H_I\). A reading to the right at \(o\) already determines the answer. The two worlds in that branch can remain indistinguishable for the whole experiment. The cost of either strategy is now two.

\clearpage
\section{Which joint answers can be missing?}\label{nonface}
For either rule, include \(I\) in \(K_L\) when one procedure of cost at most \(L\) recovers the whole vector \(f_I\). This follows the definition of the observation complex in \cite[\S10]{logic} with a specified travel cost. A \emph{minimal nonface} is an excluded set whose every proper subset is included. By \eqref{eq:hull},
\[
 H_I=\bigcup_{i\in I}H_{\{i\}},\qquad
 L_{\rm adaptive}(I)=\max_{i\in I}L_{\rm adaptive}(\{i\})\qquad(I\ne\varnothing).
\]
Thus for adaptive walks the complex is a simplex on the individually affordable outputs. In fact the same rule, following the direction up to depth \(L\), learns them all. For a fixed route, separate branches can compete for the budget.

\subsection*{A criterion on the table alone}
Keep distinct world names even when two rows coincide. On the worlds form a graph with an edge of color \(i\) between two rows if they differ in exactly coordinate \(i\). A \emph{full rainbow matching} is a choice of one edge of each color, with no shared endpoint \cite{rainbow}. The graph need not be properly colored.

\begin{theorem}[Disjoint witnesses]\label{thm:rainbow}
Let \(m\ge2\). The full set \(\{1,\ldots,m\}\) of Boolean outputs is a minimal nonface for fixed routes for some injective placement in the four-regular tree, some start and some budget, if and only if the table graph has a full rainbow matching. Necessity holds on every tree.
\end{theorem}
\begin{proof}
Write \(H\) for the subtree of all outputs. For each \(i\), removing \(i\) must change \(H\), since it reduces the cost. Some terminal vertex \(v_i\ne o\) of \(H\) is therefore absent from the reduced subtree. It is the junction of a pair \(x_i,y_i\) with different outputs. The pair differs only at \(i\), or its junction would remain. Moreover \(v_i\) belongs to \(H_{\{i\}}\) alone among the single-output subtrees. The \(v_i\) are distinct terminal vertices, so their descendant sets in the rooted tree are disjoint. Each pair lies in its own such set.

Conversely take a rooted binary tree with \(m\) leaves. Extend their branches to the same positive depth \(D\), chosen larger than the number of unused worlds. At the \(i\)-th leaf put one endpoint of the chosen pair and put the other one child beyond it. Place unused worlds on a spare branch from the root at depths less than \(D\). This finite tree embeds in the four-regular tree.

Every chosen leaf is required for the full list. No junction is deeper than \(D\). On removing \(i\), the last edge leading to its leaf disappears because the only worlds below that edge now agree. At least one other pair remains, so the height stays \(D\). The fixed cost drops by at least two. Set the budget two below the full cost.
\end{proof}
\edit{Counting copies}
If only the set of allowed rows is prescribed and each must occur, choose one edge of each color on that set, now allowing shared endpoints. A row of degree \(d\) in this choice needs \(\max(1,d)\) copies. This many suffice by giving each incident edge its own copy. Minimizing the sum over the choices gives the least possible number of worlds. If a color is absent, no multiplicities can help.

\clearpage
\section{Why five rows need seven worlds}\label{seven}
Return to the five truth patterns of Section~\ref{intro}. In the original experiment, any two columns can be obtained in two binary questions, whereas all three distinguish five rows \cite[\S10]{logic}. Could this same missing triangle arise solely from a restriction on how far a fixed route can travel?

\begin{corollary}\label{cor:seven}
For fixed routes with full readings, the least number of worlds with exactly these five patterns and a minimal nonface \(\{P,Q,R\}\) is seven.
\end{corollary}
\begin{proof}
The row \bits{111} has no neighbor in the table graph. Every edge joins \bits{000} to a row of weight one. Theorem~\ref{thm:rainbow} requires three distinct copies of \bits{000}, the three singleton rows and at least one \bits{111}. Figure~\ref{fig:seven} realizes this bound.
\end{proof}

\par\medskip\begingroup\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\coordinate (o) at (0,0);
\foreach \i/\x/\y/\z/\w/\code/\d in {P/-1.58/-.7/-2.55/-1.13/100/left,Q/0/1.18/0/2.05/010/above,R/1.58/-.7/2.55/-1.13/001/right}{
 \coordinate (u\i) at (\x,\y);
 \coordinate (v\i) at (\z,\w);
 \draw[line width=1.5pt,sea] (o)--(u\i);
 \draw[line width=.9pt,rust] (u\i)--(v\i);
 \draw[fill=white,ink,thick] (u\i) circle (2.6pt);
 \fill[rust] (v\i) circle (2.6pt);
 \node[\d=1pt,rust] at (v\i) {\texttt{\code}};
}
\fill[ink] (o) circle (2.6pt);
\node[below=6pt,ink] at (o) {\(o\) \texttt{111}};
\node[right=3pt,ink] at (uQ) {\(u_Q\) \texttt{000}};
\node[left=4pt,ink] at (vQ) {\(v_Q\)};
\node[above=3pt,ink] at (uP) {\(u_P\) \texttt{000}};
\node[above=3pt,ink] at (uR) {\(u_R\) \texttt{000}};
\node[below=2pt,ink] at (vP) {\(v_P\)};
\node[below=2pt,ink] at (vR) {\(v_R\)};
\node[sea,left=2pt] at (0,.63) {\(r\)};
\end{scope}
\draw[faint] (3.9,-1.45)--(3.9,2.35);
\begin{scope}[xshift=7.15cm]
 \coordinate(P) at (-1.95,-.92);
 \coordinate(R) at (1.95,-.92);
 \coordinate(Q) at (0,2.07);
 \coordinate(T) at (0,.08);
 \fill[soft] (P)--(R)--(Q)--cycle;
 \fill[sea!18] (Q)--(T)--(R)--cycle;
 \fill[sea!6] (P)--(T)--(R)--cycle;
 \draw[sea,thick] (P)--(Q)--(R)--cycle (P)--(T)--(Q) (T)--(R);
 \foreach \p/\d in {P/below left,Q/above,R/below right}{
  \fill[ink] (\p) circle (2.4pt) node[\d=2pt] {\(\p\)};
 }
 \fill[rust] (T) circle (2.4pt) node[right=3pt,yshift=3pt] {\(T\)};
 \node[ink,font=\footnotesize] at (-.53,.61) {\(P,Q\)};
 \node[ink,font=\footnotesize] at (.53,.61) {\(Q,R\)};
 \node[ink,font=\footnotesize] at (0,-.58) {\(P,R\)};
\end{scope}
\end{tikzpicture}
\par\captionof{figure}{Left, the seven worlds carry five distinct output patterns. Each long arm has length \(r\ge1\). The last edge of each branch joins \(u_i\) to \(v_i\). Right, at budget \(3r\) the outer triangle is missing as a face. The three shaded faces use three different routes.}\label{fig:seven}\par\endgroup\medskip

Place \bits{111} at the start \(o\). At \(u_i\) put \bits{000}, and at \(v_i\) put the row with its only one in column \(i\). The two worlds on arm \(i\) direct the observer from \(o\) towards \(u_i\). They first become distinguishable at \(u_i\). For any nonempty list of \(q\) columns, the required subtree consists of precisely the \(q\) selected arms up to the vertices \(u_i\). Hence
\[
 L_{\rm fixed}=(2q-1)r,\qquad L_{\rm adaptive}=r .
\]
In particular the costs of a fixed route are \(r,3r,5r\). The common conjunction
\(T=P\wedge Q=P\wedge R=Q\wedge R\) holds only at \(o\) and is read there for free. At budget \(3r\) the three faces with \(T\) fill the boundary, even though no fixed route recovers all three columns.

\edit{What was preserved}
These are prescribed outputs. The readings used to learn them are directions. Giving each copy of \bits{000} mass \(1/15\) and each other world mass \(1/5\) even preserves the original joint distribution. Collapsing the three copies to a single world preserves that distribution too, but destroys the three disjoint witnesses.
\edit{Two roles for the same five patterns}
Here the patterns are the answers written on worlds. We next use them as readings available to the observer. In the first role \bits{000} can name three different worlds. In the second it says that the observer is standing at the hidden world.

\clearpage
\section{How four walls give the five rows}\label{caysec}
We now specify an integral realization of the direction code. Put \(O=(1,0,0)\) and
\[
 \Lambda=\{(H,X,Y)\in\Z^3:H^2-X^2-Y^2=1,\ H>0\},
 \qquad \pair{x}{y}=H_xH_y-X_xX_y-Y_xY_y .
\]
On the real upper sheet \(\cosh d_{\mathbb H}(x,y)=\pair{x}{y}\). We use graph distance to charge for moves and hyperbolic distance for perpendicular projection.

The order-four Hecke group \(\Gamma_4\) is generated on the upper half-plane by
\(J\tau=-1/\tau\) and \(U\tau=-1/(\tau+\sqrt2)\). In the Lorentz coordinates of
\cite[eq.~(2.7)]{cayley} these act by
\[
 J=\begin{pmatrix}3&-2&2\\2&-2&1\\-2&1&-2\end{pmatrix},\qquad
 U(H,X,Y)=(H,Y,-X),\qquad A=JU^2,\quad B=U^{-1}AU .
\]
Join \(x,y\in\Lambda\) when \(\pair{x}{y}=3\). By \cite[Theorem~3.1 and Corollary~3.2]{cayley} this is a four-regular tree. Every vertex is \(gO\) for a unique reduced word in the free generators \(A,B\). We use this free subgroup to fix the frame at every station.

\edit{The two actions}
From \(s=gO\) the four neighbors are \(g\ell O\), with \(\ell=A,B,A^{-1},B^{-1}\). A step appends a letter on the right, with cancellation if needed. In the frame at \(s\), the fixed world \(x\) has coordinates \(z=g^{-1}x\). A step to \(g\ell O\) changes them to \(\ell^{-1}z\). For \(N_0=(1,1,-1)\), the readings satisfy
\begin{equation}\label{eq:duality}
 a_i(z)=\pair{U^iz}{N_0}=\pair{x}{gU^{-i}N_0},\quad 0\le i<4 .
\end{equation}
Thus we may keep \(x\) fixed and move the four normals. This is the frame version of the observer--wall correspondence in \cite[Corollary~2.2]{centers}.

\begin{lemma}\label{lem:sign}
At \(z=O\) all readings are positive. Otherwise exactly one is negative and its index gives the first letter towards \(x\), in the order \(A,B,A^{-1},B^{-1}\).
\end{lemma}
\begin{proof}
Writing \(z=(H,X,Y)\), the readings in order are
\[
 H-X+Y,\quad H-X-Y,\quad H+X-Y,\quad H+X+Y .
\]
Away from \(O\), neither spatial coordinate vanishes, by factoring a difference of squares. Thus \(|X|+|Y|>H>\big||X|-|Y|\big|\). For the letter \(\ell_i\) in position \(i\), direct substitution gives \(H(\ell_i^{-1}z)=\pair{z}{\ell_iO}=H+2a_i(z)\). Repeatedly remove the indicated letter. Height decreases to one, so no step undoes its predecessor. Reversing the reductions yields a reduced expression \(z=\ell_i\cdots O\). Uniqueness gives the claimed first letter.
\end{proof}
Consequently \(P=[X>0]\), \(Q=[Y<0]\), \(R=[XY<0]\) give exactly the code of Figure~\ref{fig:first}. This choice singles out \(P,Q\) and orients the line of \(A\). The abstract table alone specifies neither choice.
In particular, on writing \(L_i=[a_i(z)<0]\), the two errors and the shared conjunction have single-wall descriptions
\[
 P\wedge\neg Q=L_1,\qquad Q\wedge\neg P=L_3,\qquad
 P\wedge Q=Q\wedge R=R\wedge P=L_0 .
\]

\clearpage
\section{The unique station of disagreement}\label{axis}
Walk along the line \(\A=\{s_j=A^jO:j\in\Z\}\), the characteristic line of \cite[Theorem~5.2]{cayley}. Denote the three bits read at \(s_j\) by \(P_j,Q_j,R_j\). All are functions of the same \(x\), evaluated in the coordinates \(A^{-j}x\). To relate them to a fixed wall, write \(x=(H,X,Y)\) in the initial frame and set
\[
 m=H-X+Y,\qquad u=H-X,\qquad v=H+Y,\qquad 2uv=1+m^2.
\]
Both factors are positive. With \(e_+=(1,1,0)\), \(e_-=(1,0,-1)\), the wall perpendicular to \(N_0\) has the unit-speed parametrization
\[
 W(s)=\frac{e^s e_++e^{-s}e_-}{\sqrt2},\qquad C=W(0),\qquad
 F(x)=W(t),\quad t=\tfrac12\log(v/u).
\]
Here \(C\) is the arithmetic center and \(F\) the perpendicular foot \cite[\S2 and Theorem~3.1]{centers}. Indeed \(\pair{x}{W(s)}=(ue^s+ve^{-s})/\sqrt2\) is minimized at \(s=t\). This proof allows either sign of \(m\) while keeping the ordered wall fixed.

\begin{theorem}[The complete record on the line]\label{thm:scan}
Let \(s_k\) be the unique nearest tree vertex on \(\A\) to \(x\). Then the row at \(s_j\) is \(e\) for \(j<k\), \(d\) for \(j>k\), and at \(j=k\) it is
\[
  b\ \text{if }t<0,\qquad a\ \text{if }t=0,\qquad c\ \text{if }t>0.
\]
In particular
\begin{equation}\label{eq:center}
 F(x)=C\ \Longleftrightarrow\ x\in\A\
 \Longleftrightarrow\ P_j(x)=Q_j(x)\ \text{for every }j\in\Z .
\end{equation}
Off the line, the sign of \(t\) tells which implication fails at the sole exceptional station.
\end{theorem}
\begin{proof}
Factor the reduced address as \(x=A^kwO\), where \(w\) is empty or starts with \(B^{\pm1}\). The initial run of \(A\)'s, allowing negative powers, ends at the tree projection \(s_k\). From any other station the path starts along the line towards \(s_k\). At \(s_k\) the three possibilities are \emph{here}, \(B^{-1}\) and \(B\).

Now \(v-u=X+Y\) is invariant under \(A\). Indeed \(A\) sends the spatial coordinates to \(2H+2X-Y\) and \(-2H-X+2Y\). At \(s_k\) the empty word gives zero. The letters \(B^{-1}\) and \(B\) give respectively \(H+X+Y<0\) and \(H-X-Y<0\) in that frame, by Lemma~\ref{lem:sign}. Their signs of \(X+Y\) are therefore negative and positive. Finally \(\sgn(t)=\sgn(v-u)\).
\end{proof}
\edit{Why this is a Pell axis}
The equality \(u=v\) is equivalent to the negative Pell equation \(m^2-2u^2=-1\). The sign of \(t\) survives a change of station on this line, although its magnitude can change. The tree projection \(s_k\) locates the station where the direction changes. The hyperbolic foot \(F(x)\) is on the reference wall and measures a different quantity.

\clearpage
\section{What a whole scan forgets}\label{forget}
The complete sequence of rows determines \(k\) and \(\sgn(t)\), and these determine the sequence. The index \(k\) is the unique zero of the sequence \(R_j\). At that index \(P_k-Q_k\) is the sign. The observation does not usually determine the world.

\par\medskip\begingroup\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=1cm,y=1cm]
 \draw[sea,very thick] (-2.7,-.38)--(2.7,-.38);
 \foreach \x in {-2,-1,1,2}{
  \draw[muted] (\x,-.79)--(\x,.03);
  \fill[ink] (\x,-.38) circle (1.8pt);}
 \draw[muted,thick] (0,-1.49)--(0,1.65);
 \draw[muted] (-.52,.68)--(.52,.68);
 \fill[ink] (0,-.38) circle (2pt) node[below right]{\(O\)};
 \node[sea,above] at (-2.47,-.38) {\(\mathcal A\)};
 \fill[ink] (0,-1.49) circle (2pt) node[right]{\(B^{-1}O\)};
 \fill[rust] (0,.68) circle (2.4pt) node[above right]{\(BO\)};
 \fill[rust] (0,1.65) circle (2.4pt) node[right]{\(B^2O\)};
 \node[muted] at (-1,-1.05) {\(s_{-1}\)};
 \node[muted] at (1,-1.05) {\(s_1\)};
\end{scope}
\draw[faint] (3.35,-1.95)--(3.35,1.95);
\begin{scope}[xshift=6.87cm,x=2.03cm,y=2.03cm]
 \pgfmathsetmacro{\rt}{sqrt(2)}
 \pgfmathsetmacro{\bpt}{1/sqrt(2)}
 \pgfmathsetmacro{\fx}{6/(sqrt(2)*(6+sqrt(10)))}
 \pgfmathsetmacro{\fy}{4/(sqrt(2)*(6+sqrt(10)))}
 \pgfmathsetmacro{\rad}{sqrt(5/8)}
 \pgfmathsetmacro{\aOne}{atan2(-1/sqrt(8),-1/sqrt(2))}
 \pgfmathsetmacro{\aTwo}{atan2(\fy-3/sqrt(8),\fx-1/sqrt(2))}
 \draw[muted] (0,0) circle[radius=1];
 \draw[sea,line width=1.15pt] (-1,0)--(1,0);
 \draw[ink,line width=1pt] (\bpt,\bpt) arc[start angle=135,end angle=225,radius=1];
 \foreach \sg in {-1,1}{
  \begin{scope}[yscale=\sg]
   \draw[rust,line width=.85pt] (0,\bpt) arc[start angle=\aOne,end angle=\aTwo,radius=\rad];
   \draw[rust,line width=.4pt] (\fx,\fy) ++({\aTwo}:.066) --++({\aTwo-90}:.066) --++({\aTwo+180}:.066);
   \fill[rust] (0,\bpt) circle (2pt);
   \fill[rust] (\fx,\fy) circle (1.8pt);
  \end{scope}}
 \fill[ink] (0,0) circle (1.7pt) node[below left,inner sep=2pt]{\(O\)};
 \fill[ink] ({\rt-1},0) circle (1.7pt) node[below right,inner sep=2pt]{\(C\)};
 \node[left] at (0,\bpt) {\(c\)};
 \node[left] at (0,-\bpt) {\(b\)};
 \node[right,rust] at (\fx,\fy) {\(F_c\)};
 \node[right,rust] at (\fx,-\fy) {\(F_b\)};
 \node[above right,ink] at (\bpt,\bpt) {\(W\)};
\end{scope}
\end{tikzpicture}
\par\captionof{figure}{At \(O\) the two worlds \(B^{-1}O\) and \(BO\) give the same reading \(m=3\) on the reference wall. Their feet have opposite coordinates on that wall. The disc uses coordinates \((X-Y,X+Y)/(\sqrt2(H+1))\). On the left the two upper worlds \(BO\) and \(B^2O\) look identical from every station on the horizontal line.}\label{fig:wall}\par\endgroup\medskip

\begin{center}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
World \(x\) & \((H,X,Y)\) & \(m\) & \((u,v)\) & \(j<0\) & \(j=0\) & \(j>0\)\\
\midrule
\(B^{-1}O\)&\((3,-2,-2)\)&3&\((5,1)\)&\(e\)&\(b\)&\(d\)\\
\(O\)&\((1,0,0)\)&1&\((1,1)\)&\(e\)&\(a\)&\(d\)\\
\(BO\)&\((3,2,2)\)&3&\((1,5)\)&\(e\)&\(c\)&\(d\)\\
\(B^2O\)&\((17,12,12)\)&17&\((5,29)\)&\(e\)&\(c\)&\(d\)\\
\bottomrule
\end{tabular}
\end{center}

\edit{One step out of the line}
No sequence of choices of stations on \(\A\), even with feedback, can distinguish the last two worlds. One move from \(O\) to \(BO\) does so. At \(BO\) the first yields \emph{here} and the second points along \(B\). Their displacements at the reference wall are \(\tfrac12\log 5\) and \(\tfrac12\log(29/5)\). More generally, two distinct worlds agree on a set of stations exactly when their connecting path avoids the set, by \eqref{eq:sep}.

\edit{Which implications fail}
Let a finite set of worlds carry a positive probability measure \(\mu\). Write \(\varepsilon(P,Q)=\mu(P\setminus Q)\) and \(d(P,Q)=\mu(P\triangle Q)\), as in \cite[\S1]{logic}. Each world off the line contributes exactly once, in just one direction. Thus
\begin{align}
 \sum_j\varepsilon(P_j,Q_j)&=\mu(t>0),&
 \sum_j\varepsilon(Q_j,P_j)&=\mu(t<0),\label{eq:dir}\\
 \sum_j d(P_j,Q_j)&=\mu(F\ne C).\label{eq:sum}
\end{align}
The sums range over \(\Z\) and have finite support. Summing signed differences instead would cancel equal masses of the two types.

\clearpage
\section{Can we discard the world names?}\label{pop}
Suppose we keep only three fractions at each station, with the same population and weights throughout. We have no list of which answers came from the same world, even at one station. Write \(p_j=\mu(P_j)\), \(q_j=\mu(Q_j)\), \(r_j=\mu(R_j)\). Let \(K(x)\) denote the index \(k\) of Theorem~\ref{thm:scan}. Write \(\alpha_j,\beta_j,\gamma_j\) for the masses with \(K=j\) and central row \(a,b,c\), respectively.

\begin{proposition}[Recovery from separate columns]\label{prop:recon}
The three sequences of marginal probabilities determine the distribution of the entire record along the line. More precisely, put
\[
 u_j^* = 1-r_j,\qquad v_j^*=\sum_{i>j}u_i^* .
\]
Then
\[
 \gamma_j=p_j-v_j^*,\qquad \beta_j=q_j-v_j^*,\qquad
 \alpha_j=u_j^*-\beta_j-\gamma_j .
\]
\end{proposition}
\begin{proof}
The event \(R_j=0\) is \(K=j\), and \(P_j\wedge Q_j\) is \(K>j\). Thus \(u_j^*\) and \(v_j^*\) are their respective masses. Subtracting the common part leaves just the two directed errors. The index and central row determine the entire record.
\end{proof}

\edit{What the first two columns leave undecided}
Give equal weights to \(O,AO\). Compare this with equal weights on \(B^{-1}O,BO\). In both experiments \(p_j=q_j\) is one for \(j<0\), one half for \(j=0\) and zero for \(j>0\). In the first experiment the centers coincide for every world. In the second they coincide for none. The third column separates the experiments, for instance by \(r_0=1/2\) versus \(0\).

\subsection*{A second calculation using the marked walks}
Take \(N\) equally weighted worlds closed under \(\sigma(H,X,Y)=(H,-Y,-X)\). This reflection commutes with \(A\) and exchanges \(P_j,Q_j\). They have the same truth count at each station. Sort \(P_j\) false first and \(Q_j\) true first, keeping both ranks of each world. Write \(e_j(x)\) for the excess of the sum of its zero-based ranks over the directed distance in the quotient grid of \cite[Theorem~3]{logic}. For clarity, if the common count is \(q\) with \(0<q<N\), the periods are \((N,-(N-q))\) and \((-q,N)\). The permitted steps are east and north. For constant columns put \(e_j(x)=0\).

In the equal-count case each \(P_j\to Q_j\) failure costs \(N\) extra steps and every other mark costs zero \cite[\S7]{logic}. The reflected failures have equal mass. Hence \eqref{eq:sum} gives
\begin{equation}\label{eq:grid}
 \mu(F\ne C)=\frac{2}{N^2}\sum_{j\in\Z}\sum_{x\in\Omega}e_j(x).
\end{equation}
For \(\{O,A^{\pm1}O,B^{\pm1}O\}\) only \(BO\) contributes, at zero. Its mark \((3,3)\) differs from \((0,1)\) by the period \((3,2)\). The nineteen-cell diagram shortens six steps to one. Thus \(2(6-1)/25=2/5\), counting both off-axis worlds.

\clearpage
\section{Travel, full readings and binary questions}\label{prices}
For \(n\ge1\) take the \(3n\) worlds
\[
 a_k=A^kO,\qquad b_k=A^kB^{-1}O,\qquad c_k=A^kBO,\qquad 0\le k<n .
\]
The question is whether \(F=C\). Only the \(a_k\) give a positive answer. We compare travel, full readings and single bits. In the last two cases we may ask at any index \(j\in\Z\) without travel cost. Two useful Boolean tests are
\[
 E_j=[P_j=Q_j],\qquad T_j=P_j\wedge Q_j=[K>j].
\]
When a menu includes \(T\) one may ask it directly. Computing it from earlier answers is always free. The entries in the table are optimal worst-case costs. A binary menu lists the tests available at every station for one unit each. A fixed list of questions is chosen in advance.

\begin{center}
\small\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}lccc@{}}
\toprule
Resource or menu & Fixed & Adaptive & Adaptive, \(n=8\)\\
\midrule
Edges walked from \(O\) & \(n-1\) & \(n-1\) & 7\\
Full station readings & \(n\) & \(\lgc{(n+1)}\) & 4\\
\(E\) & \(n\) & \(n\) & 8\\
\(E,T\) & \(n\) & \(1+\lgc n\) & 4\\
\(P,Q,R\), \(n\ge3\) & \(2n\) & \(2+\lgc{(n+1)}\) & 6\\
\(P,Q,R,T\) & \(2n\) & \(2+\lgc n\) & 5\\
\bottomrule
\end{tabular}
\end{center}

\edit{Travel and full readings}
The pairs \(a_k,b_k\) force the entire segment from \(O\) to \(s_{n-1}\) into \eqref{eq:hull}. It suffices to walk that segment. At a distance, the \(n\) disjoint pairs force \(n\) fixed stations by Proposition~\ref{prop:stations}. With adaptive full readings, a query settles at most its own group and splits the remaining groups into at most two intervals. Depth \(d\) handles at most \(1+2(2^{d-1}-1)=2^d-1\) groups by induction from depth zero. A middle station attains this bound by recursion. Even allowing stations off the line cannot help. A station in a side branch sees at most one exceptional world, and a full reading at the attachment point can simulate it.

\edit{Testing agreement}
On an all-passing branch, \(E\) alone must test every index. For a fixed list, threshold tests cannot separate two worlds of one group, so all \(n\) tests remain necessary. With feedback, bisect by \(T\) and then test \(E\). Conversely at depth \(d\ge1\) at most \(2^{d-1}\) complete groups can be settled. At depth one only one group is possible. A first threshold splits the groups into two sets. A first equality test leaves all but at most one group intact on its passing branch, and \(1+2^{d-2}\le2^{d-1}\) for \(d\ge2\).

We prove the two remaining rows in the appendix. For \(P,Q,R\) alone the exceptional costs at \(n=1,2\) are two and three. Thus making \(T\) a primitive saves one question exactly at powers of two from four onwards.

\clearpage
\appendix
\section{How much does a fourth question buy?}\label{app}
We use the deterministic decision-tree model on a promise, as in \cite{decision,logic}. Choosing an index and a column returns one bit. Number the groups from right to left by \(i=1,\ldots,n\), so that group \(i\) has original index \(k=n-i\). In this appendix use \(a_i,b_i,c_i\) and \(P_i,Q_i,R_i,T_i\) in the new numbering. Group \(i\) has row \(d=\bits{001}\) at tests with index less than \(i\), row \(e=\bits{111}\) at larger indices, and one of \bits{000}, \bits{010}, \bits{100} at \(i\). Thus \(T_j=[i<j]\).

\begin{proposition}\label{prop:bits}
For \(n\ge3\) the optimal adaptive depth is \(2+\lgc{(n+1)}\) with \(P,Q,R\) and \(2+\lgc n\) with \(P,Q,R,T\). For \(n=1,2\) both depths are \(n+1\). The optimal fixed length is \(2n\) in both menus.
\end{proposition}

\subsection*{Upper bounds and compulsory questions}
The two worlds \(a_i,c_i\) differ only at \(P_i\), and \(a_i,b_i\) only at \(Q_i\). A fixed list must therefore contain all \(2n\) of these tests, which suffice. With \(T\) one can find \(i\) by bisection and then ask \(P_i,Q_i\).

Without \(T\) find the first true \(P\) by bisection among the \(n+1\) possible indices \(\ell=1,\ldots,n+1\). Indeed, \(P_j\) switches from zero to one at \(i\) for \(c_i\) and at \(i+1\) for both remaining inputs. The outside bits at \(0,n+1\) are known from the promise. The two questions \(Q_{\ell-1},Q_\ell\) finish the decision.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Input & \(\ell\) & \((Q_{\ell-1},Q_\ell)\) & On the line\\
\midrule
\(a_i\)& \(i+1\)& \((0,1)\)& yes\\
\(b_i\)& \(i+1\)& \((1,1)\)& no\\
\(c_i\)& \(i\)& \((0,0)\)& no\\
\bottomrule
\end{tabular}
\end{center}
For one group read its two bits. For two groups first use \(R_1\) to choose the group.

\begin{lemma}[Every reachable leaf is a singleton]\label{lem:singleton}
For either menu, a correct decision tree separates all \(3n\) inputs, even though the desired output is one bit.
\end{lemma}
\begin{proof}
If \(a_i,a_j\) with \(i<j\) share a leaf, neither \(P_j\) nor \(Q_j\) was asked, so \(b_j\) reaches it too. If \(b_i,c_i\) share a leaf, so does \(a_i\). Finally suppose off-line inputs from groups \(i<j\) share a leaf. The earlier input differs from \(a_i\) at just one bit. On that bit it is one and every input from the later group is zero. The bit was not asked, so \(a_i\) also reaches the leaf. Each case contradicts correctness.
\end{proof}

The leaf bound settles the small cases \(n=1,2,3\) for the three-column menu. We can also restrict any successful tree to a smaller set of inputs and still require distinct leaves for them, even when some of their original companions have been deleted.

\clearpage
\subsection*{Lower bound when the conjunction is available}
Consider \(r\) complete groups and one input from a strictly later group. Let \(r=2^h\). Separating all these inputs requires at least \(h+3\) bits, even with the fourth question.

For \(r=1\), no test divides the four inputs two against two. At the complete group each of \(P,Q\) singles out one member, \(R\) singles out the later input, and \(T\) is constant. At other indices the complete group stays intact. Three bits are necessary.

For even \(r\), one branch of any first test retains \(r/2\) complete groups and a later input. For a threshold cut take the initial part when it has more than half the groups and the final part otherwise. In the first case a spare group supplies a later input. In the second the original extra input remains. A test of \(R\) deletes at most one complete group or the extra input on its larger branch. If the extra input is lost, a spare complete group supplies its replacement. A \(P\) or \(Q\) test that splits a group in the first half leaves the second half together with the extra input. When it splits a group in the second half, the first half remains together with at least one input of the split group. Tests outside the complete groups make only threshold cuts or constant splits. This proves the induction. Taking the greatest power of two strictly below \(n\) gives \(2+\lgc n\) for \(n>1\).

\subsection*{Lower bound with only the original three columns}
Four complete groups require five bits. Suppose four bits suffice. A first \(R\) leaves at least nine inputs on one branch. So does \(P_1\) or \(P_4\). By symmetry it remains to consider \(P_2,P_3\). We may discard constant tests.
\begin{itemize}
\item The zero branch of \(P_2\) has \(a_2,b_2\) and the last two complete groups. To fit eight inputs into three further bits requires a four--four split. A test at group 2 peels off at most two inputs. At group 3 the possible nonconstant splits are three--five, and at group 4 they are two--six or three--five.
\item The one branch of \(P_3\) has two complete groups followed by \(c_3\). A three--four split requires \(P_2,Q_2,R_1\) or \(R_2\), by inspection of the rows. In every case the four inputs on one side are a complete group and a later input. The preceding four-input argument excludes depth two for them.
\end{itemize}
For \(2^h\) groups a first test splits at most one group. One branch retains \(2^{h-1}\) consecutive complete groups, also for an \(R\) test deleting an interior group. Induction from four groups gives \(h+3\) for \(h\ge2\). Restricting to the largest power of two at most \(n\) proves \(2+\lgc{(n+1)}\) for \(n\ge4\). This proves Proposition~\ref{prop:bits}.\hfill\(\square\)

\edit{Where the saving comes from}
A single \(T\) test cuts between groups. A \(P\) or \(Q\) test can cut through a group and leave a single extra input on the larger branch. At four groups this forces the fifth question. The doubling argument propagates that obstruction to all higher powers of two.
\clearpage
\phantomsection\addcontentsline{toc}{section}{One placement for several missing faces}
\section*{One placement for several missing faces}
Theorem~\ref{thm:rainbow} concerns one prescribed minimal nonface. Suppose several lists on the same table each have their own disjoint witnesses, with rows compared only on the list in question. When can a single placement and a single travel budget realize them all as minimal nonfaces? The junctions required for one list may lie on paths already needed for another. The common subtrees in \eqref{eq:hull} retain this information, which is lost if the matchings are considered separately.

\phantomsection\addcontentsline{toc}{section}{Scope and provenance}
\section*{Scope and provenance}
The five rows, the marked grid and the observation complex come from \cite{logic}. The integral tree, its free generators and its characteristic line come from \cite{cayley}. The ordered null coordinates and the two centers come from \cite{centers}. The present results concern the cost of learning prescribed outputs, the placement criterion for a missing face and the information retained by observations along the line. The proofs do not rely on the finite checks.

Mingli Yuan developed the antecedent models of finite logic, the Cayley tree and the two wall centers, and proposed studying the finite experiment from a moving observer's point of view. OpenAI Codex developed the arguments and examples in this manuscript, checked references, ran finite tests, drew the figures and drafted the English text. The text is primarily AI-generated.

\begingroup\small
\phantomsection
\endgroup
\end{document}